\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[a4paper,textwidth=155mm,top=26mm,bottom=25mm,headheight=15pt,headsep=12pt,footskip=28pt]{geometry}
\usepackage{fancyhdr}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,54,84}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Counting zero sums on elliptic curves by valuations of Semaev polynomials},
pdfauthor={Oleg Ziakun},pdfsubject={Elliptic curves over local and finite fields},
pdfkeywords={summation polynomials, valuations, elliptic curves, sumsets, additive energy}}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\OO}{\mathcal O}
\newcommand{\good}{\mathcal G}
\newcommand{\xx}{\mathbf x}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\av}{\mathbb E}
\newcommand{\size}[1]{\lvert #1\rvert}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\eps}{\varepsilon}
\newcommand{\card}{\#}
\newcommand{\eqn}[1]{\eqref{#1}}
\newcommand{\papername}{Counting zero sums on elliptic curves\\[2pt]by valuations of Semaev polynomials}
\newcommand{\byline}{Oleg Ziakun}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}\papername\par}
\ifx\byline\empty\else\vspace{9pt}{\large\byline\enspace{\normalsize\textperiodcentered}\enspace
  {\normalsize\href{mailto:olegziakun@gmail.com}{\texttt{olegziakun@gmail.com}}}\par}\fi
\vspace{8pt}
{\small 12 December 2026\par}
\end{center}
\vspace{3pt}
\begin{abstract}
\noindent
For a short integral Weierstrass equation and a prime $p>3$ of good
reduction, we count ordered zero sums of points over $\F_p$ with
prescribed abscissas. If the associated integer value $N$ of the
$n$th Semaev summation polynomial is nonzero, the number of tuples
is at most $2\ord_p N$. The constant is sharp, even for four
distinct abscissas. The estimate allows repeated abscissas and points of
order two. Its proof separates signed sums in characteristic zero and
bounds the Galois orbits of their abscissas. As an application, for the
set $F$ of points with $1\le x\le\lfloor p^{1/m}\rfloor$, we obtain
$|mF|\sim p/m!$ and asymptotic uniqueness of unordered representations
on a density-one set of primes. The sufficient condition improves from
$m!\ge v(p)64^m\log(2p)$ to $m!\ge v(p)4^m\log(2p)$, uniformly for
$2\le m\le K\log\log p$ and each prescribed $v(p)\to\infty$.
\end{abstract}
\smallskip
\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 11G07. Secondary 11B13, 11G05, 14H52.}

\section{A local counting theorem}\label{sec:intro}
Fix $A,B\in\Z$ with $4A^3+27B^2\ne0$. Write $E$ for the curve
$y^2=g(x)=x^3+Ax+B$, with identity $O$. Let $\good$ be the set of
primes $p>3$ not dividing $4A^3+27B^2$. For $n\ge3$ and
$\xx=(x_1,\ldots,x_n)\in\Z^n$, put
\[
 R_p(\xx)=\card\left\{(Q_1,\ldots,Q_n)\in(E(\F_p)\setminus\{O\})^n:
    \ x(Q_i)=\bar x_i\ \text{for every }i,\quad \sum_i Q_i=O\right\}.
\]
Here $\bar x_i$ denotes reduction modulo $p$. Each tuple is counted once,
even if one or more of its entries equal their negatives.
Let $S_n$ denote the integral summation polynomial of Semaev
\cite[Theorem~1]{Semaev}, with the normalization in Section~\ref{sec:proof}.

\begin{theorem}[Local multiplicity bound]\label{thm:local}
For every $p\in\good$ and every $\xx\in\Z^n$ with
$N=S_n(\xx;A,B)\ne0$,
\begin{equation}\label{eq:local}
                    R_p(\xx)\le 2\ord_p N .
\end{equation}
The coefficient $2$ is best possible even for $n=4$ and pairwise
distinct abscissas modulo $p$.
\end{theorem}

A zero of $S_n$ modulo $p$ detects a relation over an algebraic closure.
Theorem~\ref{thm:local} bounds the number of relations over the prime
field using the exponent of $p$ in a single nonzero integer. For instance,
if $p\mid N$ but $p^2\nmid N$, any solution containing a point with
nonzero ordinate determines every solution up to simultaneous negation.
Indeed, it and its negative already exhaust the bound.

\begin{corollary}[Divisibility across primes]\label{cor:incidence}
For $N\ne0$ one has
\begin{equation}\label{eq:weighted}
 \prod_{\substack{p\in\good\\R_p(\xx)>0}}p^{\ceil{R_p(\xx)/2}}\ \mid\ |N|,
 \qquad
 \sum_{p\in\good} R_p(\xx)\log p\le 2\log|N|.
\end{equation}
\end{corollary}
\begin{proof}
Theorem~\ref{thm:local} bounds each exponent by $\ord_p N$. This also
shows that the product is finite. Taking logarithms gives the second claim.
\end{proof}

\paragraph{Relation to earlier work.}
Semaev's summation polynomials encode the existence of zero sums
\cite{Semaev}. Barroero, Capuano, M\'erai, Ostafe and Sha
\cite[Lemmas 3.7--3.8]{BCMOS} give a recursive formulation and height
bounds in a problem involving reduction modulo primes.
Products indexed by signs also occur in Saito, Yokoyama, Kobayashi
and Yamamoto \cite[Lemma 1 and Theorem 4]{SYKY}, who relate summation
polynomials to norms of elliptic net polynomials.
Akbary, Bleaney and Yazdani \cite[Proposition 1.7]{ABY} relate valuations
of normalized net polynomials to denominators for independent rational
points. Here the objects counted are actual tuples in a prescribed fibre
over $\F_p$. We allow coincidences among the abscissas, with no
independence hypothesis on the points.

The distinction between a sign pattern and a tuple matters at a point
of order two. In the proof, a factor counting redundant signs also bounds
the size of a local Galois orbit. Their cancellation gives a constant
independent of the number of summands.

\paragraph{Application to intervals.}
For an integer $1\le Y<p$, let
\[
 F_p(Y)=\{Q\in E(\F_p)\setminus\{O\}: x(Q)\in\{\bar1,\ldots,\bar Y\}\}.
\]
Both ordinates are retained when distinct. For a finite subset $F$ of an
abelian group and $r\ge1$, let $rF$ be its $r$-fold sumset, with repetitions
allowed. Let $M_r(F)$ be the number of size-$r$ multisets drawn from $F$
and $U_r(F)$ the number whose sum is attained by exactly one such
multiset. The same integer $U_r(F)$ counts uniquely represented elements
of $rF$.

\begin{theorem}[Factorial asymptotic and uniqueness]\label{thm:factorial}
Let $K>0$ and let $v:\N\to\R$ tend to $+\infty$. There is a set
$\mathcal S\subseteq\good$ of natural density one among the primes such
that, as $p\to\infty$ in $\mathcal S$, the following assertions hold
uniformly for integers $2\le m\le K\log\log p$. Put
$X=\floor{p^{1/m}}$, $F=F_p(X)$ and $f=|F|$.
Whenever
\begin{equation}\label{eq:test}
                    m!\ge v(p)\,4^m\log(2p),
\end{equation}
one has
\begin{equation}\label{eq:asym}
 |mF|\sim \frac{f^m}{m!}\sim\frac{p}{m!},\qquad
 \frac{U_m(F)}{M_m(F)}\longrightarrow1,\qquad
 \frac{U_m(F)}{|mF|}\longrightarrow1 .
\end{equation}
For $r=m-1$ on the same interval, throughout the full range of $m$,
\begin{equation}\label{eq:minus}
 |rF|\sim\frac{f^r}{r!},\qquad
 \frac{U_r(F)}{M_r(F)}\longrightarrow1,\qquad
 \frac{U_r(F)}{|rF|}\longrightarrow1 .
\end{equation}
\end{theorem}

Density one means $\card\{p\le x:p\in\mathcal S\}/\pi(x)\to1$.
The set may depend on $E,K,v$ and works for every error tolerance.
No monotonicity of $v$ is imposed. The last ratio in \eqn{eq:asym}
concerns only elements represented by a sum.

Theorem~2 of \cite{Sul} gives these conclusions with $64^m$ in
\eqn{eq:test} and already includes \eqn{eq:minus}. Its Proposition~7
bounds the number of choices of ordinates for each contributing prime by
$2^{2m}$. Using \eqn{eq:weighted} instead replaces $16^m$ by $4^m$ in
the relevant mean estimate. Controlling the endpoints of each interval
before summing the factorial tail avoids a further exponential loss.
Section~\ref{sec:orders} exhibits orders covered by \eqn{eq:test} for
which even the condition with $16^m$ fails.

\section{Proof of the local bound}\label{sec:proof}
In the short Weierstrass model the initial polynomial is
\begin{align*}
 S_3(X,Y,Z)={}&(X-Y)^2 Z^2-2\big((X+Y)(XY+A)+2B\big)Z\\
              &+(XY-A)^2-4B(X+Y).
\end{align*}
For $n\ge4$ we use the recursion
\[
 S_n(X_1,\ldots,X_n)=\operatorname{Res}_T
 \big(S_{n-1}(X_1,\ldots,X_{n-2},T), S_3(X_{n-1},X_n,T)\big).
\]
The resultant is taken in the polynomial ring before specialization.
Over an algebraically closed field of characteristic zero, $S_n=0$
exactly when affine points over the prescribed abscissas can sum to $O$
\cite{Semaev,BCMOS}.

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Write $a=\ord_p N$. Assume $R_p(\xx)>0$ and fix one tuple
$(Q_1,\ldots,Q_n)$ counted by $R_p(\xx)$. Work over
$L=\overline{\Q}_p$ with the valuation $\nu$ normalized by $\nu(p)=1$
and valuation ring $\OO_L$. Good reduction gives a homomorphism
$E(L)\to\widetilde E(\overline{\F}_p)$, by passage through finite
extensions \cite[Chapter VII, Proposition 2.1]{Sil}. We view the $Q_i$
as points of the reduced curve.

\smallskip\noindent\textit{Separation of the lifts.}
For $i=2,\ldots,n$, choose integers $x'_i\equiv x_i\pmod{p^{a+1}}$
and points $P_i$ over $x'_i$ reducing to $Q_i$. For each such $x'_i$,
both roots of $y^2=g(x'_i)$ are integral, and one reduces to $y(Q_i)$.
Thus there are infinitely many possible $P_i$ for each index.
We can choose them so that all $2^{n-1}$ sums
\[
                T_s=\sum_{i=2}^n s_iP_i,\qquad s_i\in\{1,-1\},
\]
are distinct. Indeed, start with the singleton $\{O\}$. If $D$ is the
set of distinct sums already constructed, the translates $D+P_i$ and
$D-P_i$ are disjoint unless $2P_i\in D-D$. Each fibre of multiplication
by $2$ is finite, so we can avoid the forbidden set. No final sum is
$O$, since $T_{-s}=-T_s$ and $s\ne-s$.

\smallskip\noindent\textit{Counting sign patterns.}
Retain those $s$ for which $\sum_{i=2}^n s_iQ_i\in\{Q_1,-Q_1\}$.
Let $t$ be the number of pairs $\{s,-s\}$ retained, and set
\[
 z=\card\{i\ge2:Q_i=-Q_i\},\qquad d=2^z .
\]
Every admissible tuple of the last $n-1$ points determines the first
point uniquely. Each such tuple arises from exactly $d$ patterns, since
a sign is redundant precisely at a self-opposite point. Hence
\begin{equation}\label{eq:count}
                         2t=dR_p(\xx).
\end{equation}
There is no extra factor when $Q_1=-Q_1$.

\smallskip\noindent\textit{Separated roots.}
For one representative of each retained pair, put $b_s=x(T_s)$.
Equal abscissas would give $T_s=\pm T_{s'}$, so the $t$ elements $b_s$
are distinct. Each $T_s$ reduces to an affine point with abscissa
$\bar x_1$. Thus $b_s\in\OO_L$ and $\nu(b_s-x_1)>0$.
The polynomial
\[
                   H(T)=S_n(T,x'_2,\ldots,x'_n)\in\Z[T]
\]
vanishes at every $b_s$, by adjoining $-T_s$ to the lifted signed
tuple. Moreover $H(x_1)\equiv N\pmod{p^{a+1}}$, so
$\nu(H(x_1))=a$. In particular none of the $b_s$ equals $x_1$.

\smallskip\noindent\textit{Cost of each root.}
Every $\sigma\in\operatorname{Gal}(L/\Q_p)$ preserves $\nu$ and fixes
$x'_i$, hence $\sigma P_i\in\{P_i,-P_i\}$. Its reduction is still $Q_i$,
whose coordinates belong to $\F_p$. A change to the opposite point can
therefore occur only at one of the $z$ indices above. It follows that
$u_s=b_s-x_1$ has at most $d$ distinct conjugates. If there are $c$ of
them, their product is fixed by the Galois group and lies in $\Q_p^*$.
All have the same positive valuation. Consequently
\[
             c\,\nu(u_s)\in\Z_{>0},\qquad \nu(u_s)\ge 1/c\ge1/d.
\]
Since $H$ has integral coefficients and the $b_s$ are distinct integral
roots, successive division by the monic polynomials $T-b_s$ gives
$H(T)=G(T)\prod_s(T-b_s)$ with $G\in\OO_L[T]$. Thus
\[
                a=\nu(H(x_1))\ge\sum_s\nu(x_1-b_s)\ge t/d .
\]
Combining this with \eqn{eq:count} proves \eqn{eq:local}.
The examples below prove sharpness.
\end{proof}

\begin{example}[Three distinct abscissas]\label{ex:three}
Take $E:y^2=x^3+1$, $p=7$ and $\xx=(1,2,4)$. Then
$S_3(1,2,4)=-56$, with valuation one. The three points with ordinate
$3$ lie on a horizontal line, as do their negatives with ordinate $4$.
Both triples sum to $O$, so $R_7(\xx)=2$.
\end{example}

\begin{example}[Sharpness for a collision of two sums]\label{ex:four}
Take $E:y^2=x^3-x+1$, $p=19$ and $\xx=(1,2,3,4)$. Direct calculation
gives
\[
 S_4(\xx)=\operatorname{Res}_T(T^2-10T-3,T^2-158T+141)
         =-258096=-19\cdot13584 .
\]
The last factor is prime to $19$. On $E(\F_{19})$ one has
\[
 (1,1)+(2,11)=(2,8),\qquad (3,5)+(4,2)=(2,11).
\]
The right sides are negatives of one another. The displayed tuple and
its simultaneous negative give $R_{19}(\xx)=2$. All four abscissas lie
in $[1,\floor{\sqrt{19}}]$, the interval used for two summands.
\end{example}

\section{Averaging the number of relations}\label{sec:mean}
Throughout the remainder, $E$ is fixed. For a large power of two $P$,
write $\av_P$ for the uniform average over $\good\cap[P,2P)$.
This set has cardinality $\asymp P/\log P$ by the prime number theorem.
All logarithms are natural.

For $r\ge2$ and $1\le Y<P$, let $D_r(p,Y)$ count ordered tuples of
$2r$ points of $F_p(Y)$ summing to $O$ in which some abscissa occurs an
odd number of times. Write $\mathcal E_r(p,Y)$ for the count without
this restriction. Since $F_p(Y)=-F_p(Y)$, the latter is also the number
of ordered pairs of $r$-tuples with equal sum.

\begin{proposition}\label{prop:mean}
For integers $r\ge2$, uniformly in $Y$ as above, there is a constant
$C_E\ge1$ such that
\begin{align}
 \av_P D_r(p,Y)
  &\ll_E Y^{r-1/48}(C_Er)^{2r}
           + \frac{r4^rY^{2r}\log(2Y)}{P}, \label{eq:odd}\\
 \av_P \mathcal E_r(p,Y)
  &\ll_E Y^r(C_Er)^{2r}
           + \frac{r4^rY^{2r}\log(2Y)}{P}. \label{eq:all}
\end{align}
\end{proposition}

\begin{proof}
Fix $\xx\in[1,Y]^{2r}\cap\Z^{2r}$ and evaluate $N=S_{2r}(\xx;A,B)$
over $\Z$. Distinct integers in this interval remain distinct modulo
every prime of the block. For $N\ne0$, Corollary~\ref{cor:incidence} gives
\begin{equation}\label{eq:pointmean}
 \av_P R_p(\xx)
   \le \frac{2\log|N|}{\card(\good\cap[P,2P))\log P}
   \ll \frac{\log|N|}{P}.
\end{equation}
In the normalization of \cite[Section 3, (2)]{Sul},
\begin{equation}\label{eq:height}
                \log|N|\ll_E r4^r\log(2Y).
\end{equation}
For completeness, let $h_n$ be the sum of the absolute values of the
coefficients of $S_n$, with $A,B$ also treated as variables. The degrees
in the shared variable in the recursion are $2^{n-3}$ and $2$.
The Sylvester determinant, bounded by the product of its row sums of
coefficient norms, gives
$h_3=28$ and $h_n\le h_{n-1}^2\,28^{2^{n-3}}$.
Hence $\log h_n\le(n-2)2^{n-3}\log28$.
With weights $1,2,3$ for the abscissas, $A,B$, respectively, the
weighted degree satisfies
$W_3=4$ and $W_n=2W_{n-1}+2^{n-2}$, so
$W_n=(n-1)2^{n-2}$. Indeed each determinant term has the sum of the
row weights less the total degree $2\cdot2^{n-3}$ in the eliminated
variable. Evaluating with $|x_i|\le Y$, $|A|\le (c_EY)^2$,
$|B|\le(c_EY)^3$, $c_E\ge1$, proves \eqn{eq:height}.
Summing \eqn{eq:pointmean} over at most $Y^{2r}$ tuples gives the second
term of each estimate.

For $N=0$ the abscissas admit a relation in characteristic zero.
By \cite[Lemma 6]{Sul} the number of such tuples with an odd multiplicity
is $\ll_E Y^{r-1/48}\exp(O_E(r\log(2r)))$. More precisely, the partition
count in the proof of that lemma gives at most
$Y^{r-1/48}(c'_E r)^{2r}$: there are at most $(2r)^{2r}$ partitions,
and the bound per partition is exponential in $r$ times
$Y^{r-1/48}$. For partitions into pairs the choice of an exceptional
pair costs at most a further factor $r$, absorbed into the exponential.
The at most $2^{2r}$ choices of ordinates can also be absorbed into
$C_E^{2r}$. This proves \eqn{eq:odd}.
For tuples with only even multiplicities, choose a pairing of the
positions and one abscissa per pair. There are at most
$(2r-1)!!\,Y^r$ choices before adjoining ordinates. This proves
\eqn{eq:all}, after increasing $C_E$.
\end{proof}

The use of a valuation in \eqn{eq:pointmean} is essential to the saving
in this argument. Counting prime divisors and then bounding the number of
tuples independently by $2^{2r}$ would multiply the second term by
$4^r$. The $4^r$ that remains in \eqn{eq:odd} comes from the height
estimate \eqn{eq:height}.

\section{The factorial asymptotic}\label{sec:factorial}
We prove Theorem~\ref{thm:factorial}. Throughout a block take
$2\le m\le K\log\log(2P)$, and write
\[
 L=L_m=\floor{P^{1/m}},\quad H=H_m=\floor{(2P)^{1/m}},
 \quad X=\floor{p^{1/m}},\quad F=F_p(X),\quad f=|F|.
\]
In particular $L\le X\le H$. Put $L_*=\min_m L_m$. Uniformly in this
range, $\log L_*\gg_K \log P/\log\log P$. Since
$L^m\ge P(1-mP^{-1/m})$, for sufficiently large $P$ we have
\begin{equation}\label{eq:end}
 L^m\ge P/2,\qquad H^m\le2P,\qquad
 (H/L)^m\le4,\qquad m\log(2H)\le2\log(2P).
\end{equation}

\subsection{Size of the interval set}\label{sec:size}
We record the uniform estimate used below. For $1\le Y\le\sqrt{2P}$,
Lemma~4 and Proposition~8 of \cite{Sul} imply
\begin{equation}\label{eq:variance}
 \av_P\bigl(\size{F_p(Y)}-Y\bigr)^2
       \ll_E \log P\big(Y^{3/2}+Y^2P^{-1/128}\big).
\end{equation}
Indeed, use $j=2$, Burgess parameter $6$, $C=2$ and $\sigma=1/128$
in that proposition. The centering term $n_1$, the number of integer
abscissas in the interval for which $g(x)$ is a nonzero square in
$\Z$, is $O_E(\sqrt Y)$ by the cited lemma. Its square is absorbed
in \eqn{eq:variance}.

Use a mesh on $[L,H]$ including both endpoints with step
$\floor{L/(\log P)^2}$, shortening the last step if necessary.
By \eqn{eq:end} there are $O((\log P)^2)$ nodes. For each node $Y$,
Chebyshev's inequality bounds the fraction of block primes with
$\big|\size{F_p(Y)}-Y\big|>Y/(\log P)^2$ by
\[
                O_E\big((\log P)^5(L_*^{-1/2}+P^{-1/128})\big).
\]
The sum over the meshes and all $m$ tends to zero. By monotonicity
between nodes, outside a fraction $o(1)$ of the block primes we have
simultaneously
\begin{equation}\label{eq:size}
 f=X\big(1+O_E((\log P)^{-2})\big),\qquad f^m/p=1+o(1).
\end{equation}
For the second relation use $X^m/p\ge1-mp^{-1/m}$ and
$m=O_K(\log\log P)$.

\subsection{Uniform control of the collision counts}
For $2\le r\le m$ define the nonnegative quantity
\[
                    Z_{r,m}(p)=\frac{D_r(p,H_m)}{L_m^r r!}.
\]
The factor $r!$ accounts for permutations in
Section~\ref{sec:collisions}. Dividing \eqn{eq:odd} by $L^r r!$ and
using \eqn{eq:end} gives
\begin{equation}\label{eq:norm}
 \av_P Z_{r,m}(p)
 \ll_E L_*^{-1/48}(C_Er)^{2r}
       +\frac{4^r\log(2P)}{r!\,L^{m-r}} .
\end{equation}
For the second term we used
$H^{2r}/(PL^r)\le \big(H^{2m}/(PL^m)\big)L^{r-m}\le8L^{r-m}$.
For $r=m$ or $r=m-1$ the first term sums to $o(1)$ over $m$,
since $\log L_*\gg_K\log P/\log\log P$ whereas
$r\log(2r)=O_K(\log\log P\log\log\log P)$.
When $r=m-1\ge2$, the second terms sum to at most a constant times
$e^4\log(2P)/L_*=o(1)$.

To handle $r=m$ put
\[
 w_P=\min_{P<j\le2P,\ j\in\N}v(j),\quad
 I_P=\{m\in\Z:2\le m\le K\log\log(2P),\
           m!\ge w_P4^m\log(2P)\}.
\]
The endpoints of a sufficiently large dyadic block are composite.
For each prime $p$ in the block, $I_P$ therefore contains every order
$2\le m\le K\log\log p$ satisfying \eqn{eq:test}. We have $w_P\to\infty$. When $I_P$ is nonempty,
$m_0=\min I_P$ tends to infinity along these blocks.
The consecutive terms $4^m/m!$ have ratio $4/(m+1)\le1/2$ for
$m\ge7$. Hence, for all large blocks with $I_P\ne\varnothing$,
\begin{equation}\label{eq:tail}
  \log(2P)\sum_{m\in I_P}\frac{4^m}{m!}
   \le 2\log(2P)\frac{4^{m_0}}{m_0!}\le\frac{2}{w_P}=o(1).
\end{equation}
This step accommodates arbitrarily slow divergence of $v$.

Let $Z(p)$ be the sum of $Z_{m,m}(p)$ over $I_P$ and of
$Z_{m-1,m}(p)$ over all $3\le m\le K\log\log(2P)$.
With $\delta_P=\av_P Z+1/\log P=o(1)$, Markov's inequality gives
$Z(p)\le\sqrt{\delta_P}$ outside a fraction at most $\sqrt{\delta_P}$
of the block primes. Intersecting with the event in \eqn{eq:size}
controls every required order at once.

\subsection{From ordered collisions to unique multisets}\label{sec:collisions}
Fix a prime surviving both estimates. Let $r$ be an order just
controlled. The case $r=1$ holds exactly when $f>0$, so we may take
$r\ge2$. Write $B_r=f^r/r!$.
Call a multiset \emph{simple} if its abscissas are distinct. After
choosing $i$ points with distinct abscissas, at most $2i$ points are
forbidden. Dividing the resulting count of ordered lists by $r!$
shows that the number of simple multisets is $B_r(1+O(r^2/f))$.
Also
\[
 M_r(F)=\binom{f+r-1}{r}=B_r(1+O(r^2/f)).
\]
Here and below the estimates are uniform, since $f\ge L_*/2$ for large
$P$. In particular, there are $o(B_r)$ nonsimple multisets.

Consider ordered pairs of distinct simple multisets with equal sum.
If their sets of abscissas differ, some abscissa appears just once
in the two lists together. Order both lists and negate the points of
the second. This gives $(r!)^2$ tuples counted by $D_r(p,H_m)$.
Splitting each tuple after its first $r$ entries and negating the second
half recovers the original ordered pair of multisets. The number of these pairs is therefore at most
\[
 \frac{D_r(p,H_m)}{(r!)^2}
    =Z_{r,m}(p)\frac{L_m^r}{r!}=o(B_r),
\]
because \eqn{eq:size} gives $(L_m/f)^r\le1+o(1)$.

If the abscissa sets agree, order the points of the first multiset
as $P_1,\ldots,P_r$ and match the second to it by abscissa. Its entries
are $\eps_iP_i$, with $\eps_i\in\{\pm1\}$. Choose $j$ where the
points differ. Then
\[
                2P_j=-\sum_{i\ne j}(1-\eps_i)P_i .
\]
There are at most four possibilities for $P_j$ once the other points
and signs have been specified. Allowing all choices of $j$ and signs
bounds the pair count by $4r2^r f^{r-1}=o(B_r)$, since
$\log f\gg_K\log P/\log\log P$.

Consequently only $o(B_r)$ simple multisets share their sum with another
simple multiset. Among those still unique, any one nonsimple multiset
can destroy uniqueness for at most one. Thus $U_r(F)\sim B_r$.
The inequalities $U_r(F)\le |rF|\le M_r(F)$ yield both uniqueness
ratios and the sumset asymptotic. For $r=m$ we use $f^m\sim p$.

Finally, take the union of the surviving primes over all sufficiently
large dyadic blocks. In blocks beyond any fixed cutoff the discarded
fractions are bounded by their supremum on that tail, which tends to
zero as the cutoff grows. Counting the last, possibly incomplete, block
in full costs at most a factor $\pi(2x)/\pi(x)=O(1)$ up to $x$.
The finitely many earlier blocks have density zero. This proves
Theorem~\ref{thm:factorial} on a single set of the asserted density.
\hfill$\square$

\section{Consequences}\label{sec:orders}
\subsection{Separating the sufficient conditions}
Let $\Lambda=\log\log p$ and let $W_0$ be the positive inverse of
$w\mapsto we^w$ on the positive real axis. For fixed $b>0$ define
\[
 t_b=\frac{\Lambda}{W_0(\Lambda/(eb))},\qquad m_b=\ceil{t_b}.
\]
The rounded order $m_4$ gives a concrete distinction between the
factorial criteria.

\begin{corollary}\label{cor:lambert}
The conclusions of Theorem~\ref{thm:factorial} hold at $m=m_4$ on a
density-one set of good primes. At this order,
\[
 \frac{m_4!}{4^{m_4}\log(2p)}\ge\sqrt{m_4}\quad\text{eventually},
 \qquad
 \frac{m_4!}{b^{m_4}\log(2p)}\longrightarrow0\quad(b>4).
\]
Moreover $m_{64}-m_4\sim(\log16)\Lambda/(\log\Lambda)^2$.
\end{corollary}

\begin{proof}
The function $g_b(t)=t\log(t/(eb))$ satisfies $g_b(t_b)=\Lambda$
and $g_b'(t)=\log(t/b)$. Thus, for large $p$,
$0\le g_b(m_b)-\Lambda\le\log(m_b/b)$. Stirling's formula gives
\[
 \frac{m_b!}{b^{m_b}\log(2p)}
  =(1+o(1))\sqrt{2\pi m_b}\,
       \exp(g_b(m_b)-\Lambda).
\]
For $b=4$ this lies between $\sqrt{m_4}$ and $O(m_4^{3/2})$ eventually.
Multiplication by $(4/b)^{m_4}$ proves the limit for $b>4$.
Since $m_4\sim\Lambda/\log\Lambda$, we may apply
Theorem~\ref{thm:factorial} with $K=1$ and $v(p)=\sqrt{m_4(p)}$,
extending $v$ arbitrarily at small arguments.
Finally $t_b\sim\Lambda/\log\Lambda$ uniformly for $4\le b\le64$,
as follows by taking logarithms in $W_0(u)e^{W_0(u)}=u$.
Implicit differentiation gives
\[
 \frac{dt_b}{d\log b}=\frac{t_b}{\log(t_b/b)}
           \sim\frac{\Lambda}{(\log\Lambda)^2}.
\]
Integrate over $\log4\le\log b\le\log64$. Rounding contributes $O(1)$.
\end{proof}

The example with $m_{16}$ in \cite[Section 5]{Sul} also satisfies
\eqn{eq:test} for a suitable diverging $v$. The calculation above shows
why the $64^m$ criterion displayed in Theorem~2 of that version does
not by itself give that example. The separation concerns sufficient
conditions. Sharpness of \eqn{eq:local} leaves open the optimal base in
\eqn{eq:test}.

\subsection{One more summand on the same interval}
The unrestricted estimate \eqn{eq:all} has a second application.
For example, in the lower bound of \cite[Theorem 3]{Sul} the factor
$16^{m+1}$ in the denominator can be replaced by $4^{m+1}$.

\begin{corollary}\label{cor:extra}
For $K,v$ as in Theorem~\ref{thm:factorial}, on a set of primes of
density one, uniformly for $2\le m\le K\log\log p$, put $r=m+1$ and
$F=F_p(\floor{p^{1/m}})$. Then
\[
 \frac{|rF|}{\card E(\F_p)}
   \gg_{E,K}\frac{1}{v(p)\,4^r\log(2p)\log\log(2p)} .
\]
In particular, for each fixed $\eps>0$ the lower bound
$\gg_{E,K,\eps}4^{-r}(\log p)^{-1-\eps}$ holds on a density-one set.
\end{corollary}

\begin{proof}
Use the block notation of Section~\ref{sec:factorial}, without restricting
$m$ to $I_P$. Now $(H/L)^{2r}\le 4^3$ by \eqn{eq:end}, as $r/m\le3/2$.
Multiplying \eqn{eq:all} by $P/L^{2r}$ gives
\[
 \av_P\frac{P\mathcal E_r(p,H)}{L^{2r}}
 \ll_E \frac{(C'_E r)^{2r}}{L}+4^r\log(2P)
 \ll_{E,K}4^r\log(2P).
\]
Here $P/L^r\le2/L$, and the first term tends to zero uniformly.
Divide by $4^r\log(2P)$ and sum over $m$. The mean of the sum is
$O_{E,K}(\log\log(2P))$. By Markov's inequality the sum is at most
$w_P\log\log(2P)$ outside a fraction $O_{E,K}(1/w_P)$ of the block
primes. On intersecting with \eqn{eq:size}, we have $f^{2r}\gg L^{2r}$.
The energy of $F$ is at most $\mathcal E_r(p,H)$ by inclusion.
Cauchy--Schwarz applied to the multiplicities of the sums gives
$|rF|\ge f^{2r}/\mathcal E_r(p,H)$. Use $\card E(\F_p)\le2p+1$,
$p<2P$ and $w_P\le v(p)$ to obtain the claim. The density argument
is the same as before. For the last assertion take
$v(p)=(\log(2p))^\eps/\log\log(2p)$ for sufficiently large $p$.
\end{proof}

\paragraph{Formal verification.}
The accompanying Lean~4 development proves the inequality in
Theorem~\ref{thm:local}, Theorem~\ref{thm:factorial}, and the
$m_4$ specialization with failure of the base-$16$ criterion.
It uses the \texttt{EllipticCoverage} development accompanying
\cite{Sul}. The sharpness examples, the general comparison of orders
and Corollary~\ref{cor:extra} are proved here separately.
The supplement lists the theorem names, versions and verification commands.

\definecolor{refblue}{RGB}{0,78,151}
\hypersetup{urlcolor=refblue}
\makeatletter
\renewcommand{\@biblabel}[1]{%
  \ifdefined\workurl\href{\workurl}{[#1]}\else[#1]\fi}
\makeatother
\newcommand{\worktitle}[1]{\href{\workurl}{#1}}
\newcommand{\workaddress}{\par\nobreak\href{\workurl}{\textsf{\workurl}}}


\begin{thebibliography}{99}
\setlength{\itemsep}{4pt}
\small
\def\workurl{https://arxiv.org/abs/1408.6623}
\bibitem{ABY}
A.~Akbary, J.~Bleaney and S.~Yazdani,
\worktitle{On symmetries of elliptic nets and valuations of net polynomials},
\emph{J. Number Theory} \textbf{158} (2016), 185--216.
\workaddress

\def\workurl{https://doi.org/10.1093/imrn/rnab171}
\bibitem{BCMOS}
F.~Barroero, L.~Capuano, L.~M\'erai, A.~Ostafe and M.~Sha,
\href{https://arxiv.org/abs/2008.00389}{Multiplicative and linear dependence in finite fields and on elliptic curves modulo primes},
\emph{Int. Math. Res. Not. IMRN} \textbf{2022} (2022), no.~20, 16094--16137.
\workaddress\qquad\href{https://arxiv.org/abs/2008.00389}{\textsf{https://arxiv.org/abs/2008.00389}}

\def\workurl{https://hexagonmath.org/2612.00647v1}
\bibitem{Sul}
D.~Sulmone (contributor),
\worktitle{\emph{Factorial coverage and additive energy of short elliptic-curve
intervals across primes of reduction}},
\worktitle{Hexagon 2612.00647v1}, 7 December 2026.
\workaddress
\par\nobreak
\href{https://doi.org/10.5281/zenodo.24670213}{Formalization archive\enspace
\textsf{https://doi.org/10.5281/zenodo.24670213}}\qquad
\href{https://github.com/sulmone/ai-research}{Source code on GitHub}

\def\workurl{https://hdl.handle.net/2324/19584}
\bibitem{SYKY}
T.~Saito, S.~Yokoyama, T.~Kobayashi and G.~Yamamoto,
\href{https://catalog.lib.kyushu-u.ac.jp/opac_download_md/19584/JMI2011A-9.pdf}{Some relations between Semaev's summation polynomials and Stange's
elliptic nets}, \emph{J. Math-for-Industry} \textbf{3} (2011), part A, 89--92.
\workaddress

\def\workurl{https://eprint.iacr.org/2004/031}
\bibitem{Semaev}
I.~Semaev,
\worktitle{\emph{Summation polynomials and the discrete logarithm problem on
elliptic curves}}, Cryptology ePrint Archive,
\worktitle{Report 2004/031}, 2004.
\workaddress

\def\workurl{https://doi.org/10.1007/978-0-387-09494-6}
\bibitem{Sil}
J.~H.~Silverman, \href{https://link.springer.com/book/10.1007/978-0-387-09494-6}{\emph{The Arithmetic of Elliptic Curves}}, second ed.,
Graduate Texts in Mathematics \textbf{106}, Springer, New York, 2009.
\workaddress
\end{thebibliography}
\end{document}